\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}
  \definecolor{publink}{rgb}{0.10,0.20,0.55}
  \definecolor{pubcite}{rgb}{0.00,0.40,0.20}
  \hypersetup{colorlinks=true,linkcolor=publink,urlcolor=publink,citecolor=pubcite,linktoc=page}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\sgn}{sgn}

\usepackage{tikz}
\usepackage{placeins}
\usetikzlibrary{arrows.meta}
\theoremstyle{definition}

\title{The extended Alon--Tarsi conjecture at orders $2p+1$}
\author{Nils Juenemann}
\date{December 9, 2026}
\newcommand{\AT}{\operatorname{AT}}
\hypersetup{pdftitle={The extended Alon-Tarsi conjecture at orders 2p+1},pdfauthor={Nils Juenemann}}

\begin{document}
\maketitle

\begin{abstract}
Zappa's extension of the Alon--Tarsi conjecture asserts that the Alon--Tarsi constant $\AT(n)$, the number of even minus
the number of odd normalised unipotent Latin squares of order $n$, is nonzero for every $n$. I prove that
$\AT(2p+1) \equiv 4p^2 \pmod{p^3}$ for every odd prime $p$. Consequently the extended conjecture holds at infinitely many odd
composite orders. The proof uses the circuit partition
polynomial of the complete directed graph and a localisation under translations of two blocks. The resulting voltage
quotient has two vertices, where a cycle-merging bijection and the insertion of loops give an exact enumeration of the relevant
routings. The congruence then follows from an elementary harmonic sum.
\end{abstract}

\section{Introduction}\label{sec:introduction}

The \emph{sign} of a Latin square is the product of the signs of its rows and columns, each read as a permutation, and
a Latin square is \emph{even} or \emph{odd} according to its sign. Alon and Tarsi \cite{AT} conjectured that for every
even $n$ the numbers $L_n^e$ and $L_n^o$ of even and odd Latin squares of order $n$ differ. For odd $n \ge 3$ the two
numbers are always equal, because swapping two columns changes the sign of every square. Zappa \cite[Section~1.2]{Zappa} proposed an
extension that also makes sense for odd $n$. A Latin square is \emph{unipotent} if all entries on its main diagonal are
equal. Following Zappa \cite[(1)]{Zappa} and Drisko \cite[(1)]{Drisko98}, the \emph{Alon--Tarsi constant} is
\[
  \AT(n) = \frac{\mathrm{fdels}(n) - \mathrm{fdols}(n)}{(n-1)!},
\]
where $\mathrm{fdels}(n)$ and $\mathrm{fdols}(n)$ count the even and odd unipotent Latin squares of order $n$ whose
diagonal symbol is one fixed symbol; equivalently, $\AT(n)$ is the number of even minus the number of odd \emph{normalised}
unipotent Latin squares (first row in order) \cite{Kotlar}. For even $n$, $L_n^e - L_n^o = n!\,(n-1)!\,\AT(n)$
\cite[(2)]{Drisko98}.

\begin{conjecture}[Zappa's conjecture]\label{conj:zappa}
$\AT(n) \ne 0$ for every $n \ge 1$.
\end{conjecture}

For odd $n$, Drisko proved Conjecture~\ref{conj:zappa} for every prime $n = p$, showing that
$\AT(p) \equiv (-1)^{(p-1)/2} \pmod p$ \cite[Theorem~4]{Drisko98}, and Kotlar gave another proof \cite[Corollary~1]{Kotlar}.
Berndsen \cite[Section~2.9.4, Theorem~2.25]{Berndsen} determined $\AT(q+2)/q$ modulo $q$ for every odd prime $q$ as a sum of
factorials, and checked that it is nonzero for all primes $q < 2^{20}$ except $q = 234781$ (see also \cite[Theorem~1.4 and
Appendix~A]{AT26}). Apart from these orders, the conjecture is, to my knowledge, known only where $\AT(n)$ has been computed,
for $n \le 16$ \cite{Zappa, SW12, AT1116}. I prove it for every order $2p + 1$, with no exceptional odd primes; for $p \ge 5$ the proof is entirely theoretical.

\begin{theorem}\label{thm:main}
For every odd prime $p$,
\[
  \AT(2p+1) \equiv 4 p^2 \pmod{p^3}.
\]
In particular $p^2$ is the exact power of $p$ dividing $\AT(2p+1)$, and $\AT(2p+1) \ne 0$.
\end{theorem}

For $p = 3$ this is the known value $\AT(7) = 368640 = 2^{13} \cdot 3^2 \cdot 5$ \cite{Zappa, SW12}; the proof below is for
$p \ge 5$. Table~\ref{tab:checks} in Section~\ref{sec:rem} compares the theorem with the exact values of $\AT(11)$ and
$\AT(15)$.

\begin{corollary}\label{cor:orders}
Zappa's conjecture holds at every order $n = 2p + 1$ with $p$ an odd prime, and in particular at infinitely many odd composite
orders that are not covered by the results of Drisko and Berndsen. Below $100$ the new orders are $27$, $35$, $87$ and $95$.
\end{corollary}

\begin{proof}
By Dirichlet's theorem there are infinitely many primes $p \equiv 13 \pmod{15}$. For each of them $2p + 1 > 3$ is divisible by
$3$ and $2p - 1 > 5$ is divisible by $5$, so $2p + 1$ is composite and not of the form $q + 2$ with $q$ prime; Theorem~\ref{thm:main}
applies to all of them. The new orders below $100$ are the composite $2p + 1 > 16$ for which $2p - 1$ is not prime.
\end{proof}

The proofs of Theorem~\ref{thm:main} for $p \ge 5$ and of Corollary~\ref{cor:orders} are formalised in Lean and checked by the
Lean kernel (Section~\ref{subsec:lean}).

\subsection{Context}\label{subsec:context}

The survey of Friedman and McGuinness \cite[Section~5.1]{FM} describes the conjecture and its many relatives. For even $n$ it is
known in particular when $n = p \pm 1$ for an odd prime $p$ (Drisko \cite{Drisko97}, Glynn \cite{Glynn}) and for further
families of orders, among them $2p$ for every prime $p \ge 7$ that is not a Wolstenholme prime \cite{AT2p}. To my knowledge, no infinite family of odd composite orders was known before. Circuit partition polynomials and routing methods were used for even orders in \cite{AT26, AT2p}. For comparison, the main result of
\cite{AT2p} and Janssen's theorem give $\AT(2p) \equiv -\frac52 p^3 W_p \pmod{p^4}$ for $p \ge 5$, with the Wolstenholme quotient
$W_p = (\binom{2p}{p} - 2)/p^3$; there the residue is an arithmetic quantity, which gives no conclusion when $p = 5$ or $p \mid W_p$, while at
the orders $2p + 1$ the normalised digit is constant. The known proofs of non-vanishing are arithmetic: they determine
the constant modulo a power of a prime $p$. At the orders $2p + 1$ the constant is divisible by $p^2$, and
Theorem~\ref{thm:main} determines the next $p$-adic digit.

\subsection{Idea and roadmap}\label{subsec:roadmap}

By a classical identity, $(-1)^{\binom n2} (n-1)!\, \AT(n)$ is the coefficient $N = c_{n-1}(J - I)$ of the monomial
$\prod_{i \ne j} x_{ij}$ in $\det(X)^{n-1}$. The cycle expansion of the determinant writes $N$ as the value at $1 - n$ of the
circuit partition polynomial of the complete directed graph, a sum over its \emph{routings} (transition systems) with a
factor $1 - n = -2p$ per cycle. The proof passes through three quantities,
\[
  \AT(2p+1) \longleftarrow N \longleftarrow b_3 \longleftarrow W_\pi(k) .
\]
Section~\ref{sec:expansion} subtracts four times the value at $-p$, which vanishes by a sign-reversing involution on cycle
colourings; modulo $p^5$ only
the routings with three and four cycles remain, and the term with four cycles vanishes modulo $p^5$ by Section~\ref{sec:reduction}. Section~\ref{sec:reduction} lets the translations of two blocks of $p$ vertices act;
a routing with fewer than $p$ cycles is fixed by at most $p$ of them, and modulo $p^2$ only the number $b_3$ of routings with
three cycles fixed by one diagonal translation remains. These are routings of a quotient digraph with two vertices whose arcs
carry voltages in $\mathbb F_p$. In Section~\ref{sec:fixed}, exchanging the two passages through the fixed vertex merges two
cycles, and removing and reinserting loops then gives an exact count on the two-vertex quotient (Proposition~\ref{prop:exact}); an averaging over relabelled arcs then reduces the congruence to a harmonic sum.
Section~\ref{sec:rem} contains numerical checks, the formalisation and open questions.
\section{The circuit partition polynomial}\label{sec:expansion}

Throughout, $X = (x_{ij})$ is an $n \times n$ matrix of independent variables, $x^M = \prod_{i,j} x_{ij}^{M_{ij}}$ for an
$n \times n$ matrix $M$ of nonnegative integers, and
\[
  c_r(M) = [x^M] \det(X)^r \qquad (r \ge 1).
\]
$J$ is the all-ones matrix and $I$ the identity matrix of order $n$. Expanding each factor of $\det(X)^{n-1}$ over
permutations, the terms that contribute to $c_{n-1}(J - I)$ are the tuples of $n - 1$ permutations whose graphs partition the
off-diagonal cells; the $k$th permutation records the positions of the $k$th off-diagonal symbol, so these tuples are exactly
the unipotent Latin squares with a fixed diagonal symbol, and each is counted with the product of the signs of its symbol
permutations. Janssen's theorem \cite[Theorem~3.2]{Janssen} (see \cite[(1.2)]{SW12}) turns this sign into $(-1)^{\binom n2}$
times the sign of the square; the factor $(n-1)!$ below counts the ways to name the off-diagonal symbols, as in the
definition of $\AT(n)$. So (see also \cite[Lemma~2.1]{AT1116})
\[
  c_{n-1}(J - I) = (-1)^{\binom n2} (n-1)!\, \AT(n) \qquad (n \ge 2).
\]

From now on $n = 2p + 1$ with $p$ an odd prime. Then $\binom n2 = p(2p+1)$ is odd, and
\begin{equation}\label{eq:N}
  N := c_{2p}(J - I) = -(2p)!\, \AT(2p+1).
\end{equation}

Let $G$ be a directed graph, possibly with loops and parallel arcs (all arcs distinguishable), in which every vertex has equal
in- and out-degree. As in \cite{AT2p}, a \emph{routing} (or transition system) of $G$ is a choice, at every vertex, of a
bijection from the arcs entering it to the arcs leaving it; it is given by its \emph{successor map} $\sigma$ on the arcs.
Following $\sigma$ splits the arcs into closed trails, the \emph{cycles} of the routing, and $\operatorname{cyc}(T)$ is the number
of cycles of a routing $T$. Routings with one cycle are Eulerian circuits, counted as cyclic sequences of arcs. For a
$(0,1)$-matrix $M$ let $G_M$ be the digraph with an arc $i \to j$ for each entry $M_{ij} = 1$, and let
\[
  j(G_M; t) = \sum_T t^{\operatorname{cyc}(T)}
\]
be its \emph{circuit partition polynomial}, the sum over the routings $T$ of $G_M$, as defined for Eulerian digraphs in
\cite[Section~4]{EMS11}. For connected $G_M$ it is $t\, m(G_M; t+1)$, where $m$ is the Martin polynomial of
an Eulerian digraph in the sense of Las Vergnas \cite[Section~3]{LV83}.

One operation on routings is used throughout the paper: exchanging the successors of two arcs.

\begin{lemma}\label{lem:merging}
Let $e \ne f$ be two arcs of $G$, and let $G'$ arise from $G$ by exchanging the heads of $e$ and $f$. For a routing of $G$
with successor map $\sigma$, the map $\sigma' = \sigma \circ (e\ f)$, that is, $\sigma'(e) = \sigma(f)$, $\sigma'(f) = \sigma(e)$ and
$\sigma' = \sigma$ elsewhere, is the successor map of a routing of $G'$. This is a bijection between the routings of $G$ and of
$G'$; it merges the cycles through $e$ and $f$ if they are different, splits the cycle through both otherwise, and leaves all
other cycles unchanged.
\end{lemma}

\begin{proof}
The head of $e$ in $G'$ is the head of $f$ in $G$, which is the tail of $\sigma(f)$, and likewise for $f$; so $\sigma'$ is a
bijection from incoming to outgoing arcs at every vertex. Composing a permutation with a transposition merges the two cycles
through its points if they are different and splits the cycle through both otherwise. The construction is an involution.
\end{proof}

In the notation of cycles, the merging reads $(e\, P)\,(f\, Q) \longleftrightarrow (e\, Q\, f\, P)$, where $P$ and $Q$ are the
remaining arcs of the two cycles in their order. If $e$ and $f$ have the same head, then $G' = G$.

\begin{lemma}\label{lem:cycle-expansion}
Let $M$ be an $n \times n$ $(0,1)$-matrix with all row and column sums equal to $s \ge 1$. Then
$c_s(M) = (-1)^{ns} j(G_M; -s)$, and $j(G_M; -r) = 0$ for every integer $r$ with $0 < r < s$.
\end{lemma}

\begin{proof}
For an integer $r \ge 1$, $j(G_M; -r)$ is the sum of $(-1)^{\operatorname{cyc}(T)}$ over the pairs of a routing $T$ and a colouring of its
cycles with $r$ colours. Colour every arc by the colour of its cycle, and fix such an arc colouring. If some vertex has two
incoming arcs of the same colour, take the first such vertex and the first such pair $e$, $f$ in a fixed order, and exchange
the successors of $e$ and $f$. By Lemma~\ref{lem:merging} (with $G' = G$) this changes the number of cycles by one and keeps all
cycles monochromatic, so the arc colouring and the chosen pair are unchanged; it is an involution that reverses the sign. Hence
only arc colourings in which the $s$ incoming arcs of every vertex have distinct colours contribute. For $r < s$ there are none,
and $j(G_M; -r) = 0$. For $r = s$ every vertex has exactly one incoming and one outgoing arc of each colour, the routing is
determined by the colouring, and the arcs of colour $i$ form the graph of a permutation $\sigma_i$ whose cycles are the cycles of
colour $i$. Since $(-1)^{\operatorname{cyc}(\sigma)} = (-1)^n \sgn \sigma$, the contribution is $(-1)^{ns} \prod_i \sgn \sigma_i$, and summing
over the ordered decompositions of $M$ into permutation matrices gives $(-1)^{ns} c_s(M)$.
\end{proof}

More generally, $[x^M] \det(I - X)^{-t} = j(G_M; t)$ as polynomials in $t$; this is the $\beta$-extension of MacMahon's Master
Theorem \cite[(3.5)]{FoataZeilberger}. Only the values at negative integers are needed here.

For $M = J - I$ the digraph $G_M$ is the complete digraph $K_n^*$ without loops, with all in- and out-degrees $2p$. Let
$a_k$ be the number of routings of $K_n^*$ with $k$ cycles. Lemma~\ref{lem:cycle-expansion} with $s = 2p$ and $r = p$ gives
\begin{equation}\label{eq:two-values}
  N = \sum_{k \ge 1} a_k (-2p)^k, \qquad 0 = \sum_{k \ge 1} a_k (-p)^k .
\end{equation}
Subtracting four times the second identity from the first gives
\[
  N = \sum_{k \ge 1} a_k (-p)^k (2^k - 4) \equiv 2p\, a_1 - 4 p^3 a_3 + 12 p^4 a_4 \pmod{p^5},
\]
since the weight $2^k - 4$ vanishes at $k = 2$ (the same device as \cite[Lemma~3.3]{AT2p}). By the BEST theorem
\cite[Theorem~6]{BEST}, $a_1$ is a multiple of $((2p-1)!)^n$, hence of $p^n$. Hence
\begin{equation}\label{eq:three-cycles}
  N \equiv -4 p^3 a_3 \pmod{p^5} \qquad \text{if } a_4 \equiv 0 \pmod p .
\end{equation}
\section{Translations and the reduction to one line}\label{sec:reduction}

\subsection{Two blocks}

Write the vertex set of $K_n^*$ as $A \cup B \cup \{\infty\}$ with $A = \{a_x : x \in \mathbb F_p\}$ and
$B = \{b_x : x \in \mathbb F_p\}$. The group $P = \mathbb F_p^2$ acts on the vertices by
\[
  (u, v) \cdot a_x = a_{x+u}, \qquad (u, v) \cdot b_x = b_{x+v}, \qquad (u, v) \cdot \infty = \infty .
\]
Every permutation of the vertices is an automorphism of $K_n^*$, so $P$ acts on the routings and preserves the number of
cycles. For a subgroup $H \le P$ and a set $X$ of routings let $X^H$ be the set of routings in $X$ fixed by $H$. The
subgroups of order $p$ are the $p + 1$ lines of $P$: the two \emph{axes} $H_A = \mathbb F_p \times 0$ and
$H_B = 0 \times \mathbb F_p$, and the $p - 1$ \emph{diagonal lines} $H_\lambda = \{(u, \lambda u)\}$, $\lambda \ne 0$. Put
$g = (1, 1)$, so that $H_1 = \langle g \rangle$, and let $b_3$ be the number of routings with three cycles fixed by $g$.
Modulo $p^2$ only these routings matter.

\begin{proposition}\label{prop:reduction}
For every prime $p \ge 5$, $p$ divides $b_3$, and
\[
  N \equiv 4 p^3 b_3 \pmod{p^5} .
\]
\end{proposition}

\subsection{Stabilisers of routings with few cycles}

A bijection that commutes with a group action maps fixed arcs to fixed arcs, and therefore maps a free orbit of incoming
arcs onto a free orbit of outgoing arcs. This observation is used in all the following proofs. The next lemma bounds the
symmetry of a routing with few cycles; it is used here and again in Section~\ref{sec:fixed}.

\begin{lemma}\label{lem:rotation}
Let a group $H$ of exponent $p$ act on the arcs of a digraph and fix a routing $T$ with fewer than $p$ cycles. Then $H$ maps
every cycle of $T$ to itself and acts on it by rotations, and every $H$-orbit of arcs has at most $p$ elements.
\end{lemma}

\begin{proof}
Every element of $H$ has order dividing $p$, so the permutation it induces on fewer than $p$ cycles is trivial; hence every
cycle is mapped to itself. An element of $H$ that maps a cycle to itself and commutes with the
successor map of $T$ shifts the cyclic sequence of its arcs, so $H$ acts on the cycle through a homomorphism to the cyclic
group of its rotations. The image is a cyclic group of exponent dividing $p$, hence of order at most $p$, and the orbit of an arc lies
on its cycle.
\end{proof}

\begin{corollary}\label{cor:stabiliser}
A routing of $K_n^*$ with fewer than $p$ cycles is fixed by at most $p$ elements of $P$.
\end{corollary}

\begin{proof}
The stabiliser $K$ of such a routing acts freely on the arcs $a_x \to b_y$, so the orbit of such an arc has $|K|$ elements, and
$|K| \le p$ by Lemma~\ref{lem:rotation}.
\end{proof}

\subsection{Routings fixed by an axis}

Routings fixed by an axis are numerous, but every vertex outside the moving block carries a free shift, and this gives a
high power of $p$.

\begin{lemma}\label{lem:axis}
For every prime $p \ge 5$, the number of routings with three cycles fixed by $H_A$ is divisible by $p^2$, and so is the
number fixed by $H_B$.
\end{lemma}

\begin{proof}
By the symmetry exchanging $A$ and $B$ it suffices to treat $H_A$. Its fixed vertices are the $p + 1$ vertices of
$F = B \cup \{\infty\}$, and it acts freely on $A$. Let $T$ be a routing fixed by $H_A$ and let $v \in F$. At $v$ the arcs
from and to $F$ are fixed by $H_A$, and the arcs $a_x \to v$ and $v \to a_x$ form one free orbit each. The bijection of $T$ at
$v$ maps the arcs coming from $F$ to arcs going to $F$, and maps $a_x \to v$ to $v \to a_{x + r_v}$ for some
$r_v \in \mathbb F_p$ and all $x$. Conversely, a fixed routing is given by an arbitrary bijection at $a_0$ (which determines
the bijections at all $a_x$), the shifts $r_v$, and a routing of the complete digraph on $F$.

The arcs among the vertices of $F$ thus form cycles of their own, at least one. The other arcs all meet $A$. The arc
$a_x \to v$ is always followed by $v \to a_{x+r_v}$, and merging the two into one step, the cycles through $A$ are the lifts of
the cycles of a routing of a digraph with one vertex and $2p$ loops: the $p - 1$ loops $a_x \to a_{x + \delta}$ with
$\delta \ne 0$, and one loop for each $v \in F$. Give the loop $a_x \to a_{x + \delta}$ the voltage $\delta$ and the loop
through $v$ the voltage $r_v$. Going once around a quotient cycle whose voltages add up to $w$ moves $a_x$ to $a_{x+w}$ (as for the
quotients in \cite[proof of Proposition~3.5]{AT2p}), so
\begin{equation}\label{eq:lift}
  \#\{\text{cycles lifting a quotient cycle of voltage } w\} = \begin{cases} 1, & w \ne 0, \\ p, & w = 0. \end{cases}
\end{equation}
This rule is used again in Section~\ref{sec:fixed}.

Now fix the bijection at $a_0$ and the routing of the digraph on $F$, such that the number of cycles on $F$ and the number of
quotient cycles add up to three (otherwise no choice of shifts gives three cycles), and let the shifts $r_v$ vary; they change the voltages, but not the quotient routing. If $T$ has three
cycles, then, since $p > 3$, the quotient routing has at most two cycles and all of them have nonzero voltage. Each loop
through a vertex of $F$ lies on exactly one quotient cycle, and a quotient cycle with $j \ge 1$ such loops has
$(p-1) p^{j-1}$ choices of their shifts with nonzero voltage. Let $t \le 2$ be the number of quotient cycles containing such
loops. If a quotient cycle without them has voltage $0$ there is no admissible choice; otherwise the number of admissible
choices of all $p + 1$ shifts is $(p-1)^t p^{p+1-t}$, which is divisible by $p^{p-1}$, and $p - 1 \ge 2$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:reduction}}

Let $X_k$ be the set of routings with $k$ cycles. Since $p \ge 5$, Corollary~\ref{cor:stabiliser} shows that every routing in
$X_3$ or $X_4$ has a trivial stabiliser or a line as stabiliser. By the orbit-stabiliser theorem the orbits of $P$ on these
routings have $p^2$ or $p$ elements. Hence $a_4 \equiv 0 \pmod p$, the routings in $X_3$ with trivial stabiliser contribute a
multiple of $p^2$ to $a_3$, and the routings with stabiliser $H$ are exactly those in $X_3^H$. These sets are disjoint for
different lines, since two lines generate $P$. Hence
\[
  a_3 \equiv |X_3^{H_A}| + |X_3^{H_B}| + \sum_{\lambda \ne 0} |X_3^{H_\lambda}| \pmod{p^2} .
\]
The permutation $b_y \mapsto b_{\lambda y}$ of the vertices, which fixes $A$ and $\infty$, conjugates $H_1$ to $H_\lambda$ and
preserves the number of cycles, so $|X_3^{H_\lambda}| = b_3$ for every $\lambda \ne 0$. With Lemma~\ref{lem:axis} this gives
$a_3 \equiv (p - 1)\, b_3 \pmod{p^2}$. The group $P$ acts on $X_3^{H_1}$ with orbits of length $p$, so $p \mid b_3$ and
$a_3 \equiv -b_3 \pmod{p^2}$. By \eqref{eq:three-cycles}, $N \equiv -4 p^3 a_3 \equiv 4 p^3 b_3 \pmod{p^5}$.
\qed
\section{Routings fixed by a diagonal translation}\label{sec:fixed}

The routings fixed by $g$ are routings of a quotient digraph with two vertices. They fall into two classes, according to
whether the two passages through $\infty$ lie on the same cycle or not.

\begin{proposition}\label{prop:b3}
For every prime $p \ge 5$, $b_3 \equiv -2p \pmod{p^2}$.
\end{proposition}

\subsection{The quotient}\label{subsec:quotient}

The translation $g$ maps $a_x \mapsto a_{x+1}$ and $b_x \mapsto b_{x+1}$ and fixes $\infty$. Give every arc between vertices of
$A \cup B$ the \emph{voltage} $y - x \in \mathbb F_p$ if it goes from $a_x$ or $b_x$ to $a_y$ or $b_y$; the voltage is
preserved by $g$. Let $T$ be a routing fixed by $g$. At $\infty$ the arcs $a_x \to \infty$, the arcs $b_x \to \infty$, the arcs
$\infty \to a_x$ and the arcs $\infty \to b_x$ form four free orbits of $\langle g \rangle$. The bijection of $T$ at $\infty$
commutes with $g$, so it maps each incoming orbit onto an outgoing orbit, and there are two cases:
\begin{itemize}
\item $\pi = \mathrm{id}$: $a_x \to \infty$ is followed by $\infty \to a_{x + r_A}$ and $b_x \to \infty$ by $\infty \to b_{x + r_B}$;
\item $\pi = \mathrm{swap}$: $a_x \to \infty$ is followed by $\infty \to b_{x + r_A}$ and $b_x \to \infty$ by $\infty \to a_{x + r_B}$,
\end{itemize}
with $r_A, r_B \in \mathbb F_p$. Merging each such pair of arcs into one step of voltage $r_A$ or $r_B$, and identifying
the vertices of $A$ and of $B$, leads to the \emph{quotient} $\Gamma_\pi$: a digraph with two vertices $A$ and $B$ and the
following $4p$ arcs, each with its voltage.
\begin{itemize}
\item $p - 1$ \emph{real} loops at $A$ and $p - 1$ real loops at $B$, with the voltages $1, \dots, p - 1$;
\item $p$ real arcs $A \to B$ and $p$ real arcs $B \to A$, with the voltages $0, 1, \dots, p - 1$;
\item two \emph{special} arcs $e_A$ from $A$ and $e_B$ from $B$, with voltages $r_A$ and $r_B$: for $\pi = \mathrm{id}$ a loop
$e_A$ at $A$ and a loop $e_B$ at $B$, for $\pi = \mathrm{swap}$ an arc $e_A \colon A \to B$ and an arc $e_B \colon B \to A$.
\end{itemize}
Figure~\ref{fig:quotient} shows $\Gamma_\pi$ for $p = 5$. Every vertex of $\Gamma_\pi$ has in- and out-degree $2p$. The arcs
at $A$ correspond to the arcs at $a_0$ (the arc $a_{-\delta} \to a_0$ to the loop of voltage $\delta$, and so on), so the
bijections of $T$ at $a_0$ and $b_0$ form a routing $T_0$ of $\Gamma_\pi$. Conversely, $\pi$, $r_A$, $r_B$ and an arbitrary
routing $T_0$ of $\Gamma_\pi$ determine a routing fixed by $g$, by translating the bijections at $a_0$ and $b_0$. The
\emph{voltage} of a cycle of $T_0$ is the sum of the voltages of its arcs. By \eqref{eq:lift}, a cycle of voltage $w$ lifts to one cycle of $T$ if $w \ne 0$ and to $p$ cycles if $w = 0$.

\begin{figure}[ht]
\centering
\resizebox{\textwidth}{!}{
\begin{tikzpicture}[
  font=\footnotesize,
  v/.style={circle, draw, thick, minimum size=7mm, inner sep=0pt},
  real/.style={-{Stealth[length=2mm]}, thick, blue!60!black},
  spec/.style={-{Stealth[length=2mm]}, thick, red!65!black, dashed}]
  \node[v] (A) at (0,0) {$A$};
  \node[v] (B) at (3.4,0) {$B$};
  \draw[real] (A) to[out=200, in=160, looseness=8] node[left] {$1,\dots,4$} (A);
  \draw[spec] (A) to[out=110, in=70, looseness=8] node[above] {$e_A\colon r_A$} (A);
  \draw[real] (B) to[out=20, in=-20, looseness=8] node[right] {$1,\dots,4$} (B);
  \draw[spec] (B) to[out=110, in=70, looseness=8] node[above] {$e_B\colon r_B$} (B);
  \draw[real] (A) to[bend left=25] node[above] {$0,\dots,4$} (B);
  \draw[real] (B) to[bend left=25] node[below] {$0,\dots,4$} (A);
  \node at (1.7,-1.75) {$\pi = \mathrm{id}$};
  \begin{scope}[shift={(8.4,0)}]
    \node[v] (A2) at (0,0) {$A$};
    \node[v] (B2) at (3.4,0) {$B$};
    \draw[real] (A2) to[out=200, in=160, looseness=8] node[left] {$1,\dots,4$} (A2);
    \draw[real] (B2) to[out=20, in=-20, looseness=8] node[right] {$1,\dots,4$} (B2);
    \draw[real] (A2) to[bend left=18] node[above, pos=0.3, fill=white, inner sep=1pt] {$0,\dots,4$} (B2);
    \draw[spec] (A2) to[bend left=65] node[above] {$e_A\colon r_A$} (B2);
    \draw[real] (B2) to[bend left=18] node[below, pos=0.3, fill=white, inner sep=1pt] {$0,\dots,4$} (A2);
    \draw[spec] (B2) to[bend left=65] node[below] {$e_B\colon r_B$} (A2);
    \node at (1.7,-1.75) {$\pi = \mathrm{swap}$};
  \end{scope}
\end{tikzpicture}}
\caption{The quotient $\Gamma_\pi$ for $p = 5$, that is, for the routings of $K_{11}^*$ fixed by $g$. Each solid arrow stands for
a bundle of parallel real arcs, one for each voltage shown; the dashed arrows are the special arcs, which come from the
passages through $\infty$ and carry the voltages $r_A$ and $r_B$.}
\label{fig:quotient}
\end{figure}

Since $p > 3$, $T$ has three cycles exactly when $T_0$ has three cycles, all of nonzero voltage. Hence
\begin{equation}\label{eq:b3-sum}
  b_3 = \sum_{\pi} \bigl( |\mathcal J_\pi| + |\mathcal S_\pi| \bigr),
\end{equation}
where $\mathcal J_\pi$ is the set of triples $(r_A, r_B, T_0)$ such that $T_0$ has three cycles of nonzero voltage and $e_A$ and
$e_B$ lie on the same cycle, and $\mathcal S_\pi$ is the corresponding set with $e_A$ and $e_B$ on different cycles.

A cycle of $T_0$ passes from $A$ to $B$ as often as from $B$ to $A$ (special arcs included). Hence, for $c \in \mathbb F_p$, the \emph{balanced
relabelling} $\rho_c$, which adds $c$ to the voltages of the real arcs $A \to B$ and subtracts $c$ from those of the real arcs
$B \to A$, does not change the voltage of any cycle without special arcs. It permutes parallel arcs and so transports routings
to routings.

\subsection{Special arcs on one cycle}

\begin{lemma}\label{lem:case-J}
For every prime $p \ge 5$ and both values of $\pi$, $|\mathcal J_\pi|$ is divisible by $p^2$.
\end{lemma}

\begin{proof}
Let $\mathcal U_\pi$ be the set of routings $T_0$ of $\Gamma_\pi$ with three cycles, $e_A$ and $e_B$ on the same cycle, and the two
other cycles of nonzero voltage. The voltage of the cycle through $e_A$ and $e_B$ is $r_A + r_B$ plus a constant, so each
$T_0 \in \mathcal U_\pi$ belongs to exactly $p(p-1)$ triples of $\mathcal J_\pi$, and $|\mathcal J_\pi| = p(p-1)\, |\mathcal U_\pi|$.

The group $\langle \rho_1 \rangle$ of order $p$ acts on $\mathcal U_\pi$, since the two cycles without special arcs keep their
voltages. The action is free. Suppose that $\rho_c$, $c \ne 0$, fixes $T_0$. By Lemma~\ref{lem:rotation}, $\rho_c$ maps each of
the three cycles to itself and rotates it. Some cycle contains one of the $2p$ real arcs between $A$ and $B$; it is rotated
nontrivially, so it contains no fixed arc, and it consists of real arcs between $A$ and $B$ only. It contains the whole orbit of such an arc, that is,
all $p$ real arcs $A \to B$ or all $p$ real arcs $B \to A$, and by balance all $2p$ of them. Such a cycle contains no special arc,
and its voltage is $2 \sum_{\delta \in \mathbb F_p} \delta = 0$, a contradiction. Hence $p \mid |\mathcal U_\pi|$ and
$p^2 \mid |\mathcal J_\pi|$.
\end{proof}

\subsection{Special arcs on different cycles}

For $(r_A, r_B, T_0) \in \mathcal S_\pi$ let $C_0$ be the cycle through $e_A$, $C_1$ the cycle through $e_B$ and $C_2$ the third
cycle. The voltage of $C_0$ is $r_A$ plus the sum $w_0$ of the voltages of its real arcs, the voltage of $C_1$ is $r_B + w_1$,
and the voltage of $C_2$ is the sum $w_2$ of the voltages of its arcs, all of which are real. Let $\mathcal R_\pi$ be the set
of routings $T_0$ of $\Gamma_\pi$ with three cycles and $e_A$, $e_B$ on different cycles; it does not depend on $r_A, r_B$. For
$T_0 \in \mathcal R_\pi$ there are $(p - 1)^2$ choices of $(r_A, r_B)$ with $r_A + w_0 \ne 0$ and $r_B + w_1 \ne 0$, so, with
the Iverson bracket ($[\mathrm{P}] = 1$ if $\mathrm{P}$ holds and $0$ otherwise),
\begin{equation}\label{eq:S-sum}
  |\mathcal S_\pi| = (p-1)^2 \sum_{T_0 \in \mathcal R_\pi} [w_2(T_0) \ne 0] .
\end{equation}
For $0 \le k \le p$ let $W_\pi(k)$ be the number of $T_0 \in \mathcal R_\pi$ with exactly $k$ real arcs $A \to B$ on $C_2$, and
$W_\pi^*(k)$ the number of those that also satisfy $w_2 \ne 0$. The condition $w_2 \ne 0$ is removed by averaging.

\begin{lemma}\label{lem:averaging}
$\displaystyle \sum_{T_0 \in \mathcal R_\pi} [w_2 \ne 0] = \frac{p - 1}{p} \sum_{k=1}^{p-1} W_\pi(k) + W_\pi^*(0) + W_\pi^*(p)$.
\end{lemma}

\begin{proof}
For $c \in \mathbb F_p$ let $\tau_c$ add $c$ to the voltages of the real arcs $A \to B$ only. It permutes parallel arcs, so it
is a bijection of $\mathcal R_\pi$; it preserves the cycles through $e_A$ and $e_B$ and the number $k$ of real arcs $A \to B$ on
$C_2$, and it changes $w_2$ to $w_2 + c k$. Averaging over $c$, each $T_0$ is counted with weight
$\frac 1p \#\{c \in \mathbb F_p : w_2(T_0) + c k \ne 0\}$, which is $(p-1)/p$ if $0 < k < p$, and $[w_2 \ne 0]$ if
$k \in \{0, p\}$.
\end{proof}

\subsection{Merging two cycles}

The numbers $W_\pi(k)$ have a closed form. It rests on two operations on routings: the merging of Lemma~\ref{lem:merging},
and the insertion of loops.

Let a vertex $v$ have out-degree $d \ge 1$ and add $L$ new loops at $v$, one after the other. When $d + i$ arcs leave $v$, a new
loop can be inserted into any of the $d + i$ passages through $v$ (between an incoming arc and its successor). Removing the loops
in reverse order recovers the routing, so the routings of the enlarged digraph in which no cycle consists of new loops only arise
from those of the old one, each in exactly
\begin{equation}\label{eq:loops}
  d\, (d+1) \cdots (d + L - 1) = \frac{(L + d - 1)!}{(d - 1)!}
\end{equation}
ways, with the same number of cycles. For example, a closed trail through $k \ge 1$ arcs $A \to B$ and $k$ arcs
$B \to A$ has $k!\,(k-1)!$ cyclic orders, and inserting $l_A$ loops at $A$ and $l_B$ loops at $B$ gives
\begin{equation}\label{eq:ec}
  k\, (l_A + k - 1)!\, (l_B + k - 1)!
\end{equation}
Eulerian circuits, in accordance with the BEST theorem \cite[Theorem~6]{BEST}. Now let $L_A, L_B \ge 0$ and $m \ge 1$, and let $\Gamma_\pi(m; L_A, L_B)$ be the digraph on the vertices $A$, $B$
with $L_A$ \emph{ordinary} loops at $A$, $L_B$ ordinary loops at $B$, $m$ ordinary arcs in each direction, and two special arcs
$e_A$ from $A$ and $e_B$ from $B$, which are loops for $\pi = \mathrm{id}$ and arcs $A \to B$, $B \to A$ for $\pi = \mathrm{swap}$. The
quotient of Section~\ref{subsec:quotient} is $\Gamma_\pi(p; p-1, p-1)$, with the real arcs as ordinary arcs, and exchanging the heads
of $e_A$ and $e_B$ turns $\Gamma_\pi$ into $\Gamma_{\pi'}$, where $\pi'$ is the other value of $\pi$.

\begin{proposition}\label{prop:exact}
For $1 \le k \le m$ let $W_\pi(k)$ be the number of routings of $\Gamma_\pi(m; L_A, L_B)$ with three cycles, $e_A$ and $e_B$ on
different cycles, and exactly $k$ ordinary arcs $A \to B$ on the third cycle. Then
\[
  W_{\mathrm{id}}(k) = \frac{m + 1 - k}{k}\, (m + L_A)!\, (m + L_B)!, \qquad W_{\mathrm{swap}}(k) = \frac{m - k}{k}\, (m + L_A)!\, (m + L_B)! .
\]
In particular, for the quotient of Section~\ref{subsec:quotient}, $W_{\mathrm{id}}(k) = ((2p-1)!)^2 (p+1-k)/k$ and
$W_{\mathrm{swap}}(k) = ((2p-1)!)^2 (p-k)/k$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:merging}, $W_\pi(k)$ is the number of routings of $\Gamma_{\pi'}(m; L_A, L_B)$ with two cycles, one through
$e_A$ and $e_B$ and one, $C_2$, with exactly $k$ ordinary arcs in each direction. Both cycles visit both vertices: $C_2$ contains
$k \ge 1$ arcs in each direction, and the other cycle contains $e_A$ and $e_B$. So no cycle consists of ordinary loops only, and by \eqref{eq:loops} these routings arise from the corresponding
routings of $\Gamma_{\pi'}(m; 0, 0)$, where both vertices have out-degree $m + 1$, in exactly
$\frac{(m+L_A)!}{m!} \frac{(m+L_B)!}{m!}$ ways each. In $\Gamma_{\pi'}(m; 0, 0)$ choose the $k$ ordinary arcs of $C_2$ in each
direction, in $\binom mk^2$ ways; $C_2$ then has $k!\,(k-1)!$ cyclic orders. The other cycle has $q = m + 1 - k$ arcs in each
direction if $\pi' = \mathrm{swap}$, and $q = m - k$ arcs in each direction and the two loops $e_A$, $e_B$ if $\pi' = \mathrm{id}$; by
\eqref{eq:ec} it has $q\, ((m-k)!)^2$ cyclic orders in both cases (none if $q = 0$). Hence
\[
  W_\pi(k) = \binom mk^2 k!\,(k-1)!\; q\, ((m-k)!)^2\, \frac{(m+L_A)!\,(m+L_B)!}{(m!)^2} = \frac qk\, (m + L_A)!\, (m + L_B)!,
\]
with $q = m + 1 - k$ for $\pi = \mathrm{id}$ and $q = m - k$ for $\pi = \mathrm{swap}$.
\end{proof}

We now return to $m = p$ and $L_A = L_B = p - 1$. The boundary terms are handled by the same merging; note that for a fixed
set of arcs the total voltage does not depend on the chosen Eulerian circuit, so the condition $w_2 \ne 0$ only selects arc
sets.

\begin{lemma}\label{lem:boundary}
For every prime $p \ge 5$, $W_\pi^*(0)$ and $W_\pi^*(p)$ are divisible by $p^2$.
\end{lemma}

\begin{proof}
If $k = 0$, then $C_2$ contains no arc between $A$ and $B$, so it stays at one vertex, say $A$, and consists of $l \ge 1$
loops there. After the merging of Lemma~\ref{lem:merging}, the other
cycle $C'$ of $\Gamma_{\pi'}$ contains all arcs between $A$ and $B$, and its out-degrees are $2p - l$ at $A$ and $2p$ at $B$. Both
factorials $(2p - l - 1)!$ and $(2p - 1)!$ in its number \eqref{eq:ec} of Eulerian circuits are divisible by $p$, because $l \le p - 1$.

If $k = p$ and $\pi = \mathrm{swap}$, then after the merging all arcs of $\Gamma_{\mathrm{id}}$ between $A$ and $B$ lie on $C_2$, and
the remaining arcs are loops at both vertices (among them $e_A$ and $e_B$), which have no Eulerian circuit; so $W_{\mathrm{swap}}^*(p) = 0$.
If $k = p$ and $\pi = \mathrm{id}$, then $C_2$ contains all $2p$ arcs between $A$ and $B$, whose voltages add up to $0$. As
$w_2 \ne 0$, it also contains a loop, say $l_A \ge 1$, and its number \eqref{eq:ec} of Eulerian circuits $p\, (l_A + p - 1)!\, (l_B + p - 1)!$ is
divisible by $p^2$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:b3} and Theorem~\ref{thm:main}}

Let $H_{p-1} = \sum_{k=1}^{p-1} 1/k$ and $\epsilon = 1$ for $\pi = \mathrm{id}$, $\epsilon = 0$ for $\pi = \mathrm{swap}$. By
Proposition~\ref{prop:exact},
\[
  \sum_{k=1}^{p-1} W_\pi(k) = ((2p-1)!)^2 \sum_{k=1}^{p-1} \frac{p + \epsilon - k}{k} = ((2p-1)!)^2 \bigl( (p + \epsilon) H_{p-1} - (p - 1) \bigr) .
\]
Here $H_{p-1} \equiv 0 \pmod p$ (pair $k$ with $p - k$), and $(2p-1)! = p\, (p-1)! \prod_{j=1}^{p-1} (p + j)$ gives $(2p-1)!/p \equiv ((p-1)!)^2 \equiv 1
\pmod p$ by Wilson's theorem. So the sum is $\equiv p^2 \pmod{p^3}$ for both values of $\pi$. By Lemmas~\ref{lem:averaging} and~\ref{lem:boundary},
\[
  \sum_{T_0 \in \mathcal R_\pi} [w_2 \ne 0] \equiv \frac{p-1}{p}\, p^2 \equiv -p \pmod{p^2}
\]
for each $\pi$. This sum is divisible by $p$, so the factor $(p - 1)^2 \equiv 1 \pmod p$ in \eqref{eq:S-sum} does not change it
modulo $p^2$, and $|\mathcal S_\pi| \equiv -p \pmod{p^2}$. With Lemma~\ref{lem:case-J} and \eqref{eq:b3-sum},
$b_3 \equiv -2p \pmod{p^2}$, which proves Proposition~\ref{prop:b3}.

For Theorem~\ref{thm:main} let $p \ge 5$. Propositions~\ref{prop:reduction} and~\ref{prop:b3} give
$N \equiv 4 p^3 b_3 \equiv -8 p^4 \pmod{p^5}$. As above, $(2p)!/p^2 = 2\, (2p-1)!/p \equiv 2 \pmod p$, so \eqref{eq:N} gives
$\AT(2p+1) = -N/(2p)! \equiv 8p^2/2 = 4 p^2 \pmod{p^3}$. The case $p = 3$ was noted after Theorem~\ref{thm:main}. \qed
\section{Concluding remarks}\label{sec:rem}

\subsection{Numerical checks}

The exact values of $\AT(n)$ for $n \le 16$ \cite{Zappa, SW12, AT1116} contain three orders of the form $2p + 1$, and
Table~\ref{tab:checks} compares them with Theorem~\ref{thm:main}.

\begin{table}[ht]
\centering
\begin{tabular}{rrcc}
\toprule
$n$ & $p$ & $v_p(\AT(n))$ & $\AT(n)/p^2 \bmod p$ \\
\midrule
$7$ & $3$ & $2$ & $1$ \\
$11$ & $5$ & $2$ & $4$ \\
$15$ & $7$ & $2$ & $4$ \\
\bottomrule
\end{tabular}
\caption{The orders $2p + 1 \le 16$, computed from the exact values in \cite{Zappa, SW12} ($n = 7$) and \cite{AT1116} ($n = 11, 15$);
the last column agrees with Theorem~\ref{thm:main}.}
\label{tab:checks}
\end{table}

For $p \ge 5$ the proof is entirely theoretical; the case $p = 3$ follows from the known value $\AT(7) = 368640$. The
assumption $p \ge 5$ enters only through $4 < p$: routings with three or four cycles then have fewer than $p$ cycles
(Lemma~\ref{lem:rotation} and Corollary~\ref{cor:stabiliser}), and a quotient cycle of voltage $0$, which lifts to $p$
cycles by \eqref{eq:lift}, cannot occur in a routing with three cycles. The
calculations below check individual steps of the argument numerically, independently of the proof;
Table~\ref{tab:p5} lists the values for $p = 5$. For primes $5 \le p \le 19$ a dynamic programme over the quotient $\Gamma_\pi$ gives $b_3/p \equiv -2 \pmod p$, and for
$p = 5, 7, 11, 13$ the two parts of \eqref{eq:b3-sum} separately agree with Lemma~\ref{lem:case-J} and with
$|\mathcal S_\pi| \equiv -p \pmod{p^2}$. Proposition~\ref{prop:exact} agrees, for every $k$, with a count cycle by cycle without
Lemma~\ref{lem:merging}, for $m \le 5$, $L_A, L_B \le 3$ and for $m = p$, $L_A = L_B = p - 1$, $p = 5, 7$.

\begin{table}[ht]
\centering
\begin{tabular}{lrl}
\toprule
quantity & value & check \\
\midrule
$\sum_{k=1}^{p-1} W_{\mathrm{id}}(k)$ & $(9!)^2 \cdot \frac{17}{2} = 1119296102400$ & $\equiv 25 \pmod{125}$ \\
$\sum_{k=1}^{p-1} W_{\mathrm{swap}}(k)$ & $(9!)^2 \cdot \frac{77}{12} = 844958822400$ & $\equiv 25 \pmod{125}$ \\
$|\mathcal J_{\mathrm{id}}|$, $|\mathcal J_{\mathrm{swap}}|$ & $25$, $275 \pmod{625}$ & $\equiv 0 \pmod{25}$ \\
$|\mathcal S_{\mathrm{id}}|$, $|\mathcal S_{\mathrm{swap}}|$ & $95$, $470 \pmod{625}$ & $\equiv -5 \pmod{25}$ \\
$b_3$ & $240 \pmod{625}$ & $b_3/5 \equiv -2 \pmod 5$ \\
$N/5^4$ & $\equiv 2 \pmod 5$ & $\equiv -8 \pmod 5$ \\
\bottomrule
\end{tabular}
\caption{The quantities of Section~\ref{sec:fixed} for $p = 5$, $n = 11$. The first two rows are Proposition~\ref{prop:exact}; the
next three rows are computer counts, and the last row follows from $b_3$ by Proposition~\ref{prop:reduction}.}
\label{tab:p5}
\end{table}

\FloatBarrier
\subsection{Formalisation}\label{subsec:lean}

Theorem~\ref{thm:main} for $p \ge 5$ and Corollary~\ref{cor:orders} are formalised in Lean~4 with Mathlib, both at release
v4.34.0, and checked by the Lean kernel. The formal proof starts from the definition of $\AT(n)$ and covers the proofs in Sections~\ref{sec:expansion}
to~\ref{sec:fixed}, including the identity $c_{n-1}(J - I) = (-1)^{\binom n2} (n-1)!\, \AT(n)$ and the BEST theorem, which are
cited in the text. Lemma~\ref{lem:cycle-expansion} is formalised for $M = J - I$, the case used here, and
Proposition~\ref{prop:exact} in its general form. In the formal proof, Proposition~\ref{prop:exact} is obtained by counting the
Eulerian circuits of the two cycles directly instead of inserting loops. The case $p = 3$, which rests on the known
value of $\AT(7)$, and the theorems of Drisko and Berndsen are not formalised; in their place the formal version of
Corollary~\ref{cor:orders} states that $2p + 1$ is composite and $2p - 1$ is not prime. The sources are in the repository
\url{https://github.com/totallyunknown/alon-tarsi-2p-plus-1} and are checked with \texttt{lake build}.

\subsection{Open questions}

The odd composite orders below $100$ not covered by the results above are $51$, $57$, $65$, $77$ and $93$. At the orders $2p - 1$
the weight $2 - 2p$ of a cycle is a unit modulo $p$, and the method does not apply. In the known values and in my computations, $\AT(2p - 1)/p \bmod p$
is $4, 2, 5, 12, 5$ for $p = 5, 7, 11, 13, 17$. For $n = ap + 1$ with $a \ge 3$ the expansion and the translations of $a$ blocks
still apply, but I do not know how to determine the first nonzero $p$-adic digit of $\AT(ap + 1)$ in this way.
\begin{enumerate}
\item Is $\AT(2p - 1)$ divisible by $p$ for every odd prime $p$, and if so, is there a formula for $\AT(2p - 1)/p$ modulo $p$?
\item Is $\AT(4p + 1) \ne 0$ for all primes $p$, or at least for infinitely many?
\item Theorem~\ref{thm:main} determines $\AT(2p+1)/p^2$ modulo $p$. Is there a closed form for it modulo $p^2$?
\end{enumerate}

\section*{Use of AI}
AI tools (Claude by Anthropic and Codex by OpenAI) were used in the course of this research to explore mathematical
ideas, develop and check proofs, implement and test computations, and prepare the manuscript.

{\small\raggedright}

\begin{thebibliography}{10}

\bibitem{AT}
Noga Alon and Michael Tarsi.
\newblock Colorings and orientations of graphs.
\newblock {\em Combinatorica}, 12(2):125--134, 1992.
\newblock \href {https://doi.org/10.1007/BF01204715}
  {\path{doi:10.1007/BF01204715}}.

\bibitem{Berndsen}
Jochem Berndsen.
\newblock Three problems in algebraic combinatorics.
\newblock Master's thesis, Eindhoven University of Technology, 2012.
\newblock URL:
  \url{https://pure.tue.nl/ws/portalfiles/portal/47046131/739259-1.pdf}.

\bibitem{Drisko97}
Arthur~A. Drisko.
\newblock On the number of even and odd {L}atin squares of order $p+1$.
\newblock {\em Advances in Mathematics}, 128(1):20--35, 1997.
\newblock \href {https://doi.org/10.1006/aima.1997.1623}
  {\path{doi:10.1006/aima.1997.1623}}.

\bibitem{Drisko98}
Arthur~A. Drisko.
\newblock Proof of the {A}lon--{T}arsi conjecture for $n=2^rp$.
\newblock {\em The Electronic Journal of Combinatorics}, 5(1):Research Paper
  28, 1998.
\newblock \href {https://doi.org/10.37236/1366} {\path{doi:10.37236/1366}}.

\bibitem{EMS11}
Joanna~A. Ellis-Monaghan and Irasema Sarmiento.
\newblock A recipe theorem for the topological {T}utte polynomial of
  {B}ollob{\'a}s and {R}iordan.
\newblock {\em European Journal of Combinatorics}, 32(6):782--794, 2011.
\newblock \href {https://doi.org/10.1016/j.ejc.2011.01.019}
  {\path{doi:10.1016/j.ejc.2011.01.019}}.

\bibitem{FoataZeilberger}
Dominique Foata and Doron Zeilberger.
\newblock Laguerre polynomials, weighted derangements, and positivity.
\newblock {\em SIAM Journal on Discrete Mathematics}, 1(4):425--433, 1988.
\newblock \href {https://doi.org/10.1137/0401043} {\path{doi:10.1137/0401043}}.

\bibitem{FM}
Benjamin Friedman and Sean McGuinness.
\newblock The {A}lon--{T}arsi conjecture: a perspective on the main results.
\newblock {\em Discrete Mathematics}, 342(8):2234--2253, 2019.
\newblock \href {https://doi.org/10.1016/j.disc.2019.04.018}
  {\path{doi:10.1016/j.disc.2019.04.018}}.

\bibitem{Glynn}
David~G. Glynn.
\newblock The conjectures of {A}lon--{T}arsi and {R}ota in dimension prime
  minus one.
\newblock {\em SIAM Journal on Discrete Mathematics}, 24(2):394--399, 2010.
\newblock \href {https://doi.org/10.1137/090773751}
  {\path{doi:10.1137/090773751}}.

\bibitem{Janssen}
Jeannette C.~M. Janssen.
\newblock On even and odd {L}atin squares.
\newblock {\em Journal of Combinatorial Theory, Series A}, 69(1):173--181,
  1995.
\newblock \href {https://doi.org/10.1016/0097-3165(95)90115-9}
  {\path{doi:10.1016/0097-3165(95)90115-9}}.

\bibitem{AT26}
Nils Juenemann.
\newblock The {A}lon--{T}arsi conjecture at orders 26, 94 and 118.
\newblock Preprint hexagon:2611.01286, 2026.
\newblock URL: \url{https://hexagonmath.org/pdf/2611.01286v1}.

\bibitem{AT2p}
Nils Juenemann.
\newblock The {A}lon--{T}arsi conjecture at orders $2p$.
\newblock Preprint hexagon:2612.00719, 2026.
\newblock URL: \url{https://hexagonmath.org/pdf/2612.00719v2}.

\bibitem{AT1116}
Nils Juenemann.
\newblock The {A}lon--{T}arsi constants of orders 11 to 16.
\newblock Preprint hexagon:2611.01511, 2026.
\newblock URL: \url{https://hexagonmath.org/pdf/2611.01511v1}.

\bibitem{Kotlar}
Daniel Kotlar.
\newblock On extensions of the {A}lon--{T}arsi {L}atin square conjecture.
\newblock {\em The Electronic Journal of Combinatorics}, 19(4):Paper 7, 2012.
\newblock \href {https://doi.org/10.37236/2269} {\path{doi:10.37236/2269}}.

\bibitem{LV83}
Michel Las~Vergnas.
\newblock Le polyn{\^o}me de {M}artin d'un graphe eul{\'e}rien.
\newblock {\em Annals of Discrete Mathematics}, 17:397--411, 1983.
\newblock \href {https://doi.org/10.1016/S0304-0208(08)73415-7}
  {\path{doi:10.1016/S0304-0208(08)73415-7}}.

\bibitem{SW12}
Douglas~S. Stones and Ian~M. Wanless.
\newblock How not to prove the {A}lon--{T}arsi conjecture.
\newblock {\em Nagoya Mathematical Journal}, 205:1--24, 2012.
\newblock \href {https://doi.org/10.1215/00277630-1543769}
  {\path{doi:10.1215/00277630-1543769}}.

\bibitem{BEST}
Tatyana van Aardenne-Ehrenfest and Nicolaas~G. de~Bruijn.
\newblock Circuits and trees in oriented linear graphs.
\newblock {\em Simon Stevin}, 28:203--217, 1951.

\bibitem{Zappa}
Paolo Zappa.
\newblock The {C}ayley determinant of the determinant tensor and the
  {A}lon--{T}arsi conjecture.
\newblock {\em Advances in Applied Mathematics}, 19(1):31--44, 1997.
\newblock \href {https://doi.org/10.1006/aama.1996.0522}
  {\path{doi:10.1006/aama.1996.0522}}.

\end{thebibliography}
\end{document}